\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{titlesec}
\definecolor{ink}{HTML}{154F5D}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.4ex}{.75ex}
\setlist{itemsep=.25em,topsep=.25em,leftmargin=1.6em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\tail}{\overline\Phi}
\newcommand{\ph}{\varphi}

\newcommand{\FDR}{\mathrm{FDR}}
\DeclareMathOperator{\sgn}{sgn}
\numberwithin{equation}{section}
\author{Wentao Meng \\ {\small Contributor \quad \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}}
\date{15 December 2026}
\title{\vspace{-19mm}\bfseries\color{ink}False discovery rate control for four two-sided Gaussian tests with a nonzero signal}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Consider the Benjamini--Hochberg procedure applied to four two-sided Gaussian tests with arbitrary dependence. We prove that whenever exactly three means vanish, the false discovery rate is strictly below the nominal level $q$ for every $0.049\le q\le0.051$. The covariance matrix may be singular, and the separation from $q$ is uniform in the nonzero mean. Conditioning on the sign of a true null leaves a single potentially nonmonotone signal coordinate on one sign. We bound its effect by comparing the two extreme rejection counts and estimating two short Gaussian intervals. Together with a known two-null argument, the result reduces the four-test question on this interval to the global null.
\end{abstract}

\section{The four-test problem}
Let $T=(T_1,\dots,T_4)$ be jointly Gaussian with arbitrary mean vector and positive semidefinite correlation matrix. Write $\Phi$ for the standard normal distribution function, $\ph$ for its density and $\tail=1-\Phi$. Put $p_i=2\tail(|T_i|)$. A true null has mean zero. At level $q$, let $t=q/4$. The Benjamini--Hochberg step-up rule \cite{bh} takes $R$ to be the largest $k\in\{1,2,3,4\}$ with $p_{(k)}\le kt$, taking $R=0$ when no such $k$ exists. It rejects all $p_i\le Rt$. If $V$ counts rejected true nulls, then $\FDR=\E[V/(R\vee 1)]$.

\begin{theorem}\label{thm}
If precisely three nulls are true and $49/1000\le q\le51/1000$, then
\[
 \FDR\le \frac{3q}{8}\left(\frac52+\frac{41q}{24}
                 +\frac{1}{15}+\frac{1}{100}\right)<q.
\]
\end{theorem}

General two-sided Gaussian dependence allows inflation of the false discovery rate \cite{dobriban,lei}. The number of tests needed for such a failure is a separate problem \cite{meng}. For four tests, the cases of zero or one true null are immediate. The case of two true nulls follows from the replication argument in \cite{lyu,meng}, recalled in Section~\ref{two}. With four true nulls, control is the four-dimensional Simes inequality \cite{simes}. The three-dimensional theorem near $5\%$ of Zhang \cite{zhang} does not decide that question. We establish the missing mixed case with three true nulls here. We make no assertion about the four-dimensional global null.

\section{Conditioning on a null coordinate}
For $0<u\le4$ write $c_u=\tail^{-1}(ut/2)$. Fix a true null $i$. Let $R_i$ be the rejection count after replacing $p_i$ by zero. Pointwise,
\begin{equation}\label{loo}
 \frac{\ind\{i\text{ rejected}\}}{R\vee1}
 =\frac{\ind\{p_i\le tR_i\}}{R_i}.
\end{equation}
In fact, if $p_i\le t R_i$, rank $R_i$ still passes after restoration, and the count cannot increase. If $p_i>tR_i$, we have $R\le R_i$ and $i$ is retained. This also covers ties.

We may change the sign of each coordinate separately. Make the signal mean $\mu$ positive. Flip $T_i$ if necessary to make its correlation with the signal nonnegative, then flip each remaining null to make its correlation with $T_i$ nonnegative. This choice may depend on $i$. Given $p_i=tu$ and $s=\sgn(T_i)$ the other coordinates admit the simultaneous representation
\[
 T_j=\mu_j+s(\rho_jc_u+W_j),\qquad
 \rho_j=\mathrm{Corr}(T_i,T_j)\in[0,1],\quad j\ne i.
\]
Indeed Gaussian regression gives a centered residual vector independent of $T_i$, and global sign reversal preserves its law. We use the same centered Gaussian vector $W$, independent of $(u,s)$, throughout. Its marginals have variances $1-\rho_j^2$, possibly zero. Its coordinates need not be independent.

For fixed $(s,W)$ denote $R_i$ in this coupling by $r_s(u)$ and put
\[
 I_s=\int_0^4 \frac{\ind\{u\le r_s(u)\}}{r_s(u)}\,\mathrm du .
\]
The null $p_i$ is uniform and its sign is fair independently of the magnitude. No contribution arises for $p_i>q$. Thus the expectation in \eqref{loo} equals $t\,\E(I_++I_-)/2$.

\subsection{Two extreme counts}
Call a coordinate monotone if for every $k$ its indicator of passing $kt$ is nonincreasing in $u$. The coordinate set to zero always passes. Write $r$ and $I$ for a count and its corresponding integral.
\begin{lemma}\label{extreme}
Always $I\le25/12$. If all other coordinates are monotone, $I\le1$. If only one of them may fail to be monotone, force its $p$-value in turn to $1$ and $0$ to obtain nonincreasing counts $r_0\le r_1$. Define
\[
 a=\sup\{u\in(0,4]:u\le r_0(u)\},\qquad
 b=\sup\{u\in(0,4]:u\le r_1(u)\}.
\]
Then $1\le a\le b\le4$ and $I\le1+g$, where $g=1-a/b\le3/4$.
\end{lemma}
\begin{proof}
On $(k-1,k]$ the integrand is at most $1/k$. Summing gives the first claim. If $r$ is nonincreasing and $d=\sup\{u:u\le r(u)\}$, then $r(u)\ge d$ for $u<d$ by approaching $d$ from below. The integrand vanishes above $d$, proving the second claim.

With one unrestricted coordinate, $r(u)$ is either $r_0(u)$ or $r_1(u)$. If that coordinate passes the rank $r_1(u)$ threshold, the count stays $r_1(u)$. Otherwise it fails every smaller threshold as well, so the count is $r_0(u)$. On $(0,a)$ the denominator is at least $a$. On $(a,b)$ a nonzero integrand requires count $r_1(u)\ge b$. Above $b$ there is no contribution. This gives $1+(b-a)/b$, with endpoints immaterial.
\end{proof}

\section{The two signs}
For each of the other two nulls, the condition
\begin{equation}\label{sufficient}
 W_j>-(1+\rho_j)c_4
\end{equation}
implies $\rho_jc_u+W_j>-c_4$ for all $u\le4$. Passing any threshold therefore requires a crossing on the positive side of this expression, and all indicators are monotone. The failure probability of \eqref{sufficient} is at most $\tail(c_4)=q/2$, since the standard deviation is at most one. For the positive sign, \eqref{sufficient} works for the signal too, since its mean is positive.

Let $N$ count failures among the three coordinates. For $N\ge2$ we have $25/12\le1+3N/4$. Thus Lemma~\ref{extreme} gives
\[
 \E I_+\le1+\tfrac34\E N\le1+9q/8.
\]
For the negative sign let $G$ denote \eqref{sufficient} for both remaining nulls. Then $\Pp(G^c)\le q$. On $G$ treat the signal as unrestricted and use $a,b,g$ in the lemma. It suffices to bound the excess above $I_-=3/2$. If $g>1/2$, then $b>2a\ge2$. Let
\begin{align*}
 E_1&=G\cap\{g>1/2,\ b\le3,\ \text{at least one remaining null passes }3t
                  \text{ at }u=2\},\\
 E_2&=G\cap\{g>1/2,\ b>3\}.
\end{align*}
Suppose $G$ holds, $g>1/2$, $b\le3$, and neither null passes $3t$ at $u=2$. Rank three cannot pass at any $u>2$ even with the signal set to zero. But $r_1(u)\ge b>2$ on $(2,b)$, so $r_1(u)=4$ there. By monotonicity the count is four throughout $(a,b)$. This accounts for the possibility that BH skips rank three and passes rank four. Consequently $I_-\le1+(b-a)/4\le3/2$.

On $E_1$ we have $g\le2/3$, and on $E_2$ we have $g\le3/4$. Using $25/12$ on $G^c$ gives
\begin{equation}\label{iminus}
 \E I_-\le \tfrac32+\tfrac7{12}q+\tfrac16\Pp(E_1)+\tfrac14\Pp(E_2).
\end{equation}

\section{Two short Gaussian intervals}
On $G$ a remaining null passes $kt$ precisely when $\rho_jc_u+W_j\ge c_k$. Write $\rho=\rho_j$. On $E_1$, $a<b/2\le3/2$ gives $r_0(3/2)<3/2$. Neither null passes rank two at this point. The definition of $E_1$ implies that some $j$ satisfies
\begin{equation}\label{first}
 c_3-\rho c_2\le W_j<c_2-\rho c_{3/2}.
\end{equation}
On $E_2$, $b>3$ gives $r_1(3)=4$, so both remaining nulls pass rank four at $u=3$. Since $a<2$ we have $r_0(2)<2$, so at least one of them fails rank three at $u=2$. Thus for some $j$,
\begin{equation}\label{second}
 c_4-\rho c_3\le W_j<c_3-\rho c_2 .
\end{equation}
We bound these events using only the unconditional marginal laws of $W_j$. Throughout the stated range of $q$ we use
\begin{equation}\label{cuts}
\begin{gathered}
 c_2<2.26,\quad c_3<2.1,\quad c_4>1.94,\qquad
 0.15<c_2-c_3<0.168,\\
 c_{3/2}-c_2>0.10,\qquad c_3-c_4<0.135 .
\end{gathered}
\end{equation}
Section~\ref{numeric} verifies these bounds. For a centered Gaussian density $f_\sigma$ of standard deviation $\sigma>0$,
\[
 f_\sigma(x)\le0.4/\sigma,\qquad
 f_\sigma(x)\le1/(\sqrt{2\pi e}|x|)<1/(4|x|)\quad(x\ne0).
\]
The second bound follows by maximizing in $\sigma$.

\paragraph{First interval.}
Its length is at most $0.168-0.10\rho$ when nonempty. For $0\le\rho\le0.99$,
\[
 \frac{0.168-0.10\rho}{\sqrt{1-\rho^2}}<\tfrac12
\]
by checking the endpoints, since the derivative has sign $0.168\rho-0.10$. Its probability is less than $0.20$. For $0.99<\rho<1$ the right endpoint is at most $(1-\rho)c_2-\rho(c_{3/2}-c_2)<-0.076$, and the length is less than $0.069$. Integration of the second density bound gives probability at most $\tfrac14\log 2<0.20$. For $\rho=1$ the residual is zero, outside this negative interval. The union bound gives $\Pp(E_1)\le0.40$.

\paragraph{Second interval.}
Nonemptiness requires $0.135-0.15\rho>0$, hence $\rho<0.9$. The lower endpoint exceeds $1.94-2.1\rho>0$, and the probability is less than
\[
 \frac{0.135-0.15\rho}{4(1.94-2.1\rho)}<0.02 .
\]
The final inequality follows by cross multiplication. Thus $\Pp(E_2)\le0.04$. Combining \eqref{iminus} with the positive-sign bound and summing over the three true nulls proves the first inequality of Theorem~\ref{thm}. At $q=0.051$ the FDR multiplier is $63931/64000<1$, and the multiplier is increasing in $q$. \hfill$\square$

\subsection{Endpoint comparisons}\label{numeric}
Each $c_u$ decreases in $q$. For $a<b$ the difference $c_a-c_b$ increases in $q$, since $\dd c_u/\dd\log q=-1/h(c_u)$ with $h(x)=\ph(x)/\tail(x)$ increasing on $(0,\infty)$ by $h'(x)=h(x)(h(x)-x)>0$. Thus \eqref{cuts} follows from the following brackets.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$q$ & $c_{3/2}$ & $c_2$ & $c_3$ & $c_4$\\
\midrule
0.049 & $>2.355$ & $(2.245,2.254)$ & $<2.093$ & ---\\
0.051 & --- & $<2.236$ & $(2.069,2.080)$ & $>1.945$\\
\bottomrule
\end{tabular}
\end{center}
To check each endpoint, compare $\tail(x)$ with $uq/8$ using
\[
 \tail(x)=\tfrac12-\frac1{\sqrt{2\pi}}\sum_{\ell\ge0}
 \frac{(-1)^\ell x^{2\ell+1}}{2^\ell\ell!(2\ell+1)}.
\]
The terms decrease in magnitude here. Partial sums ending at $\ell=18,19$ enclose the integral, and $0.39894227<1/\sqrt{2\pi}<0.39894229$ suffices. The ancillary script \texttt{check.py} verifies the comparisons with rational arithmetic.

\section{Reduction to the global null}\label{two}
For completeness we recall the two-null argument of \cite{meng}, using the replication comparison of \cite{lyu}. For two true null $p$-values $U,V$ form the four-entry vectors with $k$ copies of $U$ and $4-k$ copies of $V$, $1\le k\le3$. The observed false discovery proportion is at most the average of their three Simes rejection indicators. If both nulls are at most $q$, all three reject. Otherwise only the smaller null can be rejected. If it first passes at rank $r\le3$, its contribution is at most $1/r$, and $(4-r)/3\ge1/r$ of the vectors reject. If there is no such rank the contribution is zero.

For each vector put $u=kt$, $v=(4-k)t$. Its rejection probability is
\[
 u+v+\Pp(U\le q,V\le q)-\Pp(U\le u,V\le q)-\Pp(U\le q,V\le v).
\]
Conditional on the magnitude of one centered Gaussian, the other magnitude is stochastically increasing in it by the folded normal formula, also for correlation $\pm1$. Thus $x\mapsto\Pp(V\le q\mid U=x)$ is nonincreasing. The first subtracted probability is at least $u/q$ times the joint term and the second at least $v/q$ times it. Each vector therefore rejects with probability at most $q$. With one true null a false rejection requires its $p$-value to be at most $q$. With no true nulls the FDR is zero. Theorem~\ref{thm} now leaves only the global null for four tests on the stated level interval.
\section*{Contribution and use of AI}
Wentao Meng is the human contributor. OpenAI Codex was used extensively for mathematical reasoning, computational checks and manuscript preparation. The text is primarily AI-generated. Human checking and understanding cover parts of the work. No external peer review or formal verification is claimed.

\end{document}